\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=26mm,bottom=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\F}{\mathcal F}
\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}

\author{Andres Aguilera\\[2pt]{\small Independent Researcher \quad $\cdot$ \quad \href{https://orcid.org/0009-0006-3160-0684}{ORCID 0009-0006-3160-0684}}}
\date{}
\hypersetup{pdfauthor={Andres Aguilera}}
\title{Laplace bounds for monotone laws, directed boundary transport, and two-thirds thresholds for union-closed families}

\newcommand{\K}{\mathcal K}
\newcommand{\HH}{\mathcal H}
\begin{document}
\maketitle
\begin{abstract}
For an inclusion-increasing probability mass function on a union-closed family, we bound the Laplace transform of set size in terms of the size of the full family and the number of mandatory elements. We also construct an upward transport that decreases every directed boundary cost on a product cube. Applied to intersection-closed families, it gives an average-size bound in every zero restriction when each closure activation has probability at most two thirds. A second sharp two-thirds criterion uses the density of intersection stabilizers. We distinguish these average-size thresholds from the general union-closed sets conjecture, which remains open.
\end{abstract}

\section{Introduction}

Reimer~\cite{R} proved that the mean size in a union-closed family of $m$ sets is at least $(\log_2 m)/2$. Theorem~\ref{lap} gives a transform inequality for increasing masses, retaining the size of the original family even after conditioning on an increasing event. Balla, Bollob\'as and Eccles~\cite{BBE} determined the minimum total size and obtained the half-frequency conclusion at cube density $2/3$. We give two other sufficient conditions for the mean to reach half the ground-set size, one involving local closure probabilities and one involving stabilizers. They apply to some much sparser families.

These are results on the mean. For the existence of a single abundant point, the density requirement can be much weaker, as in~\cite{Ec,G}. Frankl's conjecture in its full generality remains open. We give all arguments for our bounds. Throughout, $\log$ denotes $\log_2$, a filter means an increasing family, and $\partial A$ counts undirected cube edges with exactly one endpoint in $A$.

We use positive correlation of increasing functions under product measures. This follows by conditioning on the last bit, using induction within sections and the nonnegative covariance of the two conditional means. Opposite monotonicities give the reverse inequality.

\section{A transform inequality for filters}

\begin{theorem}\label{lap}
Let $\F\subseteq 2^I$ be nonempty and union-closed, $n=|I|$ and $L=\log|\F|$. Let $P$ be a probability mass function increasing on $\F$ under inclusion. Suppose $S\subseteq X$ almost surely under $P$ and $s=|S|$. For $0<t\le1$, put $b=(1+t)/2$. Then
\[
             \E_P t^{|X|}\le t^s b^{L-s}.
\]
\end{theorem}
\begin{proof}
On the filter $V$ of sets $y$ containing some member, write $\pi(y)$ for the largest member contained in $y$. Fix a coordinate order. Starting at $X$, generate $Y$ one bit at a time. At $i$ test
$U_i=Y_{<i}\cup\{i\}\cup X_{>i}$. If $i\notin\pi(U_i)$ choose a fresh fair bit for $Y_i$. Otherwise keep $X_i$.

The intermediate set with emitted prefix and original suffix contains $X$ and has projection $X$. Indeed a new member made available by adding $i$ would use $i$, and when $X_i=1$ the test always keeps it. Conversely every $y\in V$ can be emitted from $\pi(y)$: whenever a new one is needed, $U_i\subseteq y$ and $i\notin\pi(y)$. The path to $y$ uses a determined number $K(y)$ of fair bits. Put
\[
 d(y)=2^{-K(y)},\qquad H(y)=P(\pi(y))\quad(y\in V),
\]
and extend both functions by zero. Both are increasing. Indeed increasing $y$ increases its projection and each test set, hence can only remove fair-bit decisions. The output law is $Hd$, and $\sum d=|\F|$ by summing conditional probabilities on each fiber.

Conditional on $X$, each random decision has $X_i=0$ and multiplier $t^{Y_i}/b$ of conditional mean one. At all other steps the bit is unchanged. Iterated conditioning gives
$\E[t^{|Y|} b^{-K(Y)}\mid X]=t^{|X|}$.
With $a=-\log b\in[0,1)$, opposite monotonicities on the subcube $y\supseteq S$ and then H\"older's inequality give
\[
 \E_P t^{|X|}
 =\sum_y t^{|y|}H(y)d(y)^{1-a}
 \le t^s b^{n-s}\sum_y H(y)d(y)^{1-a}
 \le t^s b^{n-s}\left(\sum_y H(y)\right)^a.
\]
Here $H$ vanishes outside that subcube and $\sum Hd=1$. Positive correlation on the full cube gives $1\ge 2^{-n}|\F|\sum H$, proving the result.
\end{proof}

In fact one can replace $L$ by $n-\log\sum H\ge L$. The uniform law on any nonempty filter relative to $\F$ qualifies. In particular for the uniform law on $\F$ and any used point $i$,
\[
 \E[t^{|X|}\mid i\in X]\le t b^{L-1},\qquad
 \E[|X|\mid i\in X]\ge (L+1)/2.
\]
The second inequality follows by taking left derivatives at one. Dividing by $t$ and integrating from zero to one gives
$\E[1/|X|\mid i\in X]\le 2(1-2^{-L})/L$ for $L>0$. Taking $S=\varnothing$ and the uniform law in Theorem~\ref{lap} gives Reimer's inequality by differentiation.

\section{A cube boundary estimate}

For a dyadic fraction $u$ let $J(u)$ be the minimum edge boundary divided by cube size for a set of density $u$. We record the facts needed below, including their short proofs.

\begin{lemma}\label{edge}
Binary initial segments minimize the boundary, independently of the dimension realizing $u$. One has
\[
 J(u)=J(1-u),\qquad J(u)=u+\tfrac12 J(2u)\quad(0\le u\le1/2).
\]
In particular $J(u)\le2/3$ everywhere, $J(u)\ge2u$ for $u\le1/3$, and $J(u)\ge u$ for $u\le2/3$.
\end{lemma}
\begin{proof}
Let $e(a)$ be the sum of the binary digit sums below $a$, starting at zero. Then
$e(a+b)\ge e(a)+e(b)+\min(a,b)$.
To see this, induct on $a+b$ with a zero part immediate. Use
$e(2c)=2e(c)+c$ and $e(2c+1)=e(c)+e(c+1)+c$. When at least one part is even, add the inequalities for the floor halves and for the ceiling halves. The minima add to $\min(a,b)$. For two odd parts $2c+1,2d+1$ use $(c,d+1)$ and $(c+1,d)$. The linear terms supply one additional unit and the two minima sum to at least $2\min(c,d)$.

Sections of sizes $a,b$ have at most $\min(a,b)$ edges between them. Induction therefore bounds the number of internal edges by $e(a+b)$, attained by the initial segment by counting downward edges. Complementation and splitting at the leading bit give the recurrences. Adding free low bits preserves normalized boundary.

For $u\le1/2$ two steps give
$J(u)=u+\tfrac12\min(2u,1-2u)+\tfrac14 J(\{4u\})$,
where braces denote fractional part. The first two terms total at most $1/2$. Symmetry and induction on the dyadic denominator give $J\le2/3$. For $u\le1/4$ two steps give $J(u)\ge2u$. For $1/4<u\le1/3$ use
$J(2u)=1-2u+J(4u-1)/2\ge2u$ by the same induction. Finally for $1/2<u\le2/3$, put $h=1-u$. Then $J(u)=h+J(1-2h)/2\ge1-h=u$. The case $u\le1/2$ follows directly.
\end{proof}

\section{Simultaneous transport of directed boundaries}

Let $\mu$ be a product measure on a finite cube with probabilities $0<p_i<1$. For a nonnegative function $f$ put
\[
 b_j(f)=\sum_{Y\ni j}\mu(Y)[f(Y)-f(Y-j)]_+ .
\]
\begin{theorem}\label{transport}
There is an increasing $F$ of the same mass as $f$, obtained by transporting $f\mu$ upwards, such that simultaneously for every $j$,
\[
 b_j(f)\ge b_j(F)=\E_\mu F(Y)\frac{\one_{\{j\in Y\}}-p_j}{1-p_j}.
\]
The map $f\mapsto F$ can be chosen order preserving. Every filter supporting $f$ also supports $F$.
\end{theorem}
\begin{proof}
Process each direction once in a fixed order. On a low-high pair $(a,b)$ in direction $i$ set $c=(1-p_i)a+p_i b$ and replace the pair by
$T(a,b)=(\min(a,c),\max(b,c))$. This transfers mass only upwards, preserves the weighted sum and is increasing in both inputs. Thus earlier monotonicities persist. It preserves $b_i$ because it only flattens reversed pairs. For $j\ne i$, let $u,v$ be the two pairs in a square with the $j$-bit respectively one and zero. Componentwise,
$(Tu-Tv)_+\le T(u\vee v)-Tv$. Averaging over $i$ bounds the new positive difference by the old one. The final identity follows by summing on pairs.
\end{proof}

For the fair cube let $A$ be a filter of density at most $2/3$ and $g$ a nonnegative decreasing function. Write $h=\one_A$ and
$D_j^-h(Y)=\one_{\{j\in Y\}}(h(Y)-h(Y-j))$, taking zero at absent bits. Then
\begin{equation}\label{budget}
  \sum_Y g(Y)\sum_j D_j^- h(Y)\ \ge\ \sum_Y g(Y)h(Y).
\end{equation}
Indeed $b_j(gh)=\E_\mu gD_j^-h$. Apply the theorem to $gh$ and integrate over the nonempty superlevel sets of $F$. Each is a filter inside $A$, and its entire edge boundary is directed out of the filter downwards. By Lemma~\ref{edge} the boundary is at least its cardinality. The argument works whenever every subfilter has this property.

\section{Activation of a point by the other coordinates}

Let $\D\subseteq2^I$ be intersection-closed and contain $\varnothing,I$. For $Y\subseteq I$ let $c(Y)$ be its least superset in $\D$. Define
\[
 h_i(Y)=\one_{\{i\in c(Y)\}}\quad(Y\subseteq I-i),\qquad
 \rho_i=2^{1-n}\sum_{Y\subseteq I-i}h_i(Y).
\]
\begin{theorem}\label{activation}
If $\rho_i\le2/3$ for all $i$, then for every $B\subseteq I$,
\[
 \sum_{P\in\D,\ P\subseteq B}(|B|-2|P|)\ge0 .
\]
\end{theorem}
\begin{proof}
Write $M(P)=|\{Y:c(Y)=P\}|$ and $g(Y)=\one_{\{c(Y)\subseteq B\}}/M(c(Y))$ for $Y\subseteq B$. For closed $Q\subseteq P$ adjoining $P\setminus Q$ injects the fiber of $Q$ into that of $P$. Thus $g$ decreases and assigns total mass one to each retained fiber. Put
\[
 C=\sum_{Y\subseteq B}\sum_{j\in B-Y}(g(Y)-g(Y+j)),\qquad
 A=\sum_{Y\subseteq B}\sum_{i\in B-Y}g(Y)h_i(Y).
\]
The desired sum is $C-2A$, since $C=\sum_Yg(Y)(|B|-2|Y|)$ and $A$ accounts for the points added by closure. Setting coordinates outside $B$ to zero can only reduce each activation probability. Hence~\eqref{budget} on $B-i$ gives
\[
 A\le \sum_{Y\subseteq B}\sum_{i\in B-Y}g(Y)\sum_{j\in Y}D_j^-h_i(Y).
\]
We show that $C$ dominates twice this last expression.

Group cube edges $Z\to Z+j$ by $P=c(Z+j)$ and $j$. If $P\not\subseteq B$ the right side is zero on this edge. Otherwise write $Q=c(Z)$. For $Q=P$ both contributions vanish. For $Q\subsetneq P$ we have $j\notin Q$, and exactly $d_Q-1$ activations change, where $d_Q=|P\setminus Q|$. Each $Q$ with $c(Q+j)=P$ and $Q\subsetneq P$ supplies $M(Q)$ edges. Multiplication by $M(P)$ leaves the inequality
\[
 \sum_{Q\subsetneq P:\ Q\in\D,\ c(Q+j)=P}
    \big[M(P)-(2d_Q-1)M(Q)\big]\ge0.
\]
Indeed $M(P)\ge2^{d_Q-1}M(Q)$ by adjoining $j$ and any subset of $P\setminus(Q+j)$ to each generator of $Q$. This suffices except at $d_Q=2,3$, where the deficit is at most $M(Q)$. If $P-j$ is not closed, adjoining all of $P\setminus(Q+j)$ without $j$ supplies another $M(Q)$ generators of $P$. Otherwise $Q_*=P-j$ occurs with $d_{Q_*}=1$. Adjoining $j$ alone to all fibers in the sum gives disjoint images, whence $M(P)\ge\sum_Q M(Q)$. The surplus of the $Q_*$ term covers every possible deficit.
\end{proof}

In union language let $\F$ consist of the complements of $\D$. For a fair subset of $I-i$, the probability that it contains $F-i$ for some $F\in\F$ through $i$ is $1-\rho_i$, by complementing the random subset. Thus a probability of at least $1/3$ for each point suffices for mean size at least $n/2$ in $\F$. This formulation will be useful even when very few sets are given as generators.

\section{Hereditary interior and stabilizers}

Now let $\D$ be any nonempty intersection-closed family on $I$, with no endpoint assumptions. Write $\K=\{s:s\subseteq x\text{ for some }x\in\D\}$ and $\HH=\{s:2^s\subseteq\D\}$. Call $y$ a stabilizer if $x\cap y\in\D$ for all $x\in\D$.

\begin{theorem}\label{stab}
We have
\[
 2\sum_{x\in\D}(2|x|-n)\le |\K|-|\HH|-|\partial\HH|.
\]
Consequently the mean size is at most $n/2$ if $|\HH|\ge|\K|/3$ or if the stabilizers have density at least $2/3$.
\end{theorem}
\begin{proof}
For $s\in\K$ let $x=c(s)$ be its least closed superset. Fix an order. Call $i$ free at $s$ if $i\in c(s_{<i}\cup x_{>i})$, and let $k(s)$ count these positions. Set $\alpha(s)=2^{-k(s)}$ on $\K$ and zero elsewhere. The free positions increase under inclusion within $\K$, so $\alpha$ decreases.

Starting at $x\in\D$, keep its bit at each step unless the closure of the emitted prefix and original suffix strictly after that bit contains $i$. In that case $x_i=1$ and we emit a fair bit. The intermediate closure stays $x$. Every $s$ with closure $x$ occurs, since whenever a one must be deleted, the tested set contains $s$ and hence forces that one. Its probability is $\alpha(s)$. Every random decision reduces the expected size by $1/2$ at that step. Summing over starting sets gives
\[
 \sum_{x\in\D}(2|x|-n)
 =\sum_{s\in\K}\alpha(s)k(s)-\sum_s\alpha(s)(n-2|s|).
\]
Exactly on $\HH$ do we have $k=0$. A nonclosed $s$ requires a deletion, and at a closed $s$ the free positions are precisely $i\in s$ for which $s-i$ is not closed. Single deletions suffice by intersection closure. The first sum is at most $(|\K|-|\HH|)/2$. The second is the sum of all upward drops of $\alpha$, at least $|\partial\HH|/2$. This proves the inequality.

Put $h=|\HH|/2^n$ and $q=|\K|/2^n$. If $h\ge q/3$, then $J(h)\ge q-h$ by Lemma~\ref{edge}, using $2h$ for $h\le1/3$ and $1-h$ otherwise. For the stabilizer family $\mathcal C$, composition gives intersection closure, and $\D$ is an order ideal in $\mathcal C$. Thus $\HH=\HH_{\mathcal C}\cap\K$. Every member of $\mathcal C$ outside its hereditary interior admits a single deletion leaving $\mathcal C$. Choosing one such deletion is injective, since two distinct extensions of the same missing set would intersect in that set. Hence
$|\HH_{\mathcal C}|\ge2|\mathcal C|-2^n$.
Positive correlation of the two decreasing events now gives $|\HH|/|\K|\ge|\HH_{\mathcal C}|/2^n\ge1/3$ at the stated density.
\end{proof}

Every member stabilizes the family. Complementation therefore recovers the density-$2/3$ mean conclusion of~\cite{BBE}. Also, in any fiber obtained by fixing a core trace $x$, every tail trace belonging to a fiber with core containing $x$ stabilizes the fiber at $x$, by intersection. This gives a local version of the same criterion.

\paragraph{Sharpness for mean size.}
Take a binary final segment $U$ of dyadic density $2/3<u<1$ on $b$ bits. Add one bit, required to be one whenever the first $b$ bits belong to $U$. The resulting family is intersection-closed with both endpoints. Its stabilizer is itself, of density $1-u/2$. The hereditary interior has density $1-u$, and the lower shadow is the full cube. The last bit has activation probability $u$ and the others have zero activation probability. The total signed size $\sum_x(2|x|-b-1)$ divided by $2^{b+1}$ equals $(u-J(u))/2$: the missing copy of $U$ has last bit zero and the sum of its control-bit signs is its edge boundary by upward closure. This is positive by Lemma~\ref{edge}. Letting $u$ decrease to $2/3$ proves sharpness of all three constants for their respective mean conclusions. Each control bit still has frequency at most one half, so these examples do not violate Frankl's conjecture.
\paragraph{Acknowledgment and license.}
OpenAI Codex assisted with the mathematical arguments, checks and writing.
The text was generated primarily with AI. The author takes responsibility
for the paper. This work is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}